\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\F}{\mathcal F}
\newcommand{\D}{\mathcal D}

\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\author{Andres Aguilera\\[2pt]{\small Independent Researcher \quad $\cdot$ \quad \href{https://orcid.org/0009-0006-3160-0684}{ORCID 0009-0006-3160-0684}}}
\date{}
\hypersetup{pdfauthor={Andres Aguilera}}
\newcommand{\HH}{\mathcal H}
\newcommand{\cA}{\mathcal A}
\newcommand{\cG}{\mathcal G}
\newcommand{\pp}{\varnothing}
\title{Sharp thresholds for disjoint minimal members\\in union-closed families}
\hypersetup{pdftitle={Sharp thresholds for disjoint minimal members in union-closed families}}
\begin{document}
\maketitle
\begin{abstract}
Suppose the minimal nonempty members of a finite union-closed family are exactly \(r\) disjoint sets of size \(k\). When must their union contain an element of frequency at least one half? For at most two sets there is no size restriction. The sharp upper limits on \(k\) are six for three sets, three for four sets and two for five or more sets. At every remaining pair of parameters, finding such an element anywhere in the family is equivalent to the full union-closed sets conjecture. For three seven-sets the least mean frequency in a fiber of nonempty rows is \(211/427\). A fiber with mean below one half has at most 97 traces. We classify equality in both bounds. We also give a reduction in which the minimal members partition the ground set and every permutation of the blocks acts on the family. The general conjecture remains open.
\end{abstract}

\section{Where must an abundant element occur?}

Throughout, \(\F\) is a finite family of finite sets, closed under pairwise
union, with at least one nonempty member. Its ground set is \(\bigcup\F\).
Put
\[
 p_x(\F)=\frac{|\{A\in\F:x\in A\}|}{|\F|},
 \qquad p(\F)=\max_{x\in\bigcup\F}p_x(\F).
\]
We call \(x\) \emph{abundant} if \(p_x(\F)\ge 1/2\).
Frankl's conjecture asserts that \(p(\F)\ge 1/2\) for every such family.
It remains open. We ask how far the list of minimal nonempty members
determines the location of an abundant element. We call these members
\emph{blocks} and write \(I\) for their union. Every nonempty member
contains a block. It may also contain parts of other blocks and points
outside \(I\).

\begin{theorem}\label{main}
Suppose the blocks are exactly \(r\) pairwise disjoint sets of size \(k\).
The following table gives all positive integers \(k\) for which an
abundant point in \(I\) is guaranteed.
\[
\begin{array}{c|cccc}
 r & 1,2 & 3 & 4 & \ge 5\\ \hline
 k & \text{all} & \le 6 & \le 3 & \le 2
\end{array}
\]
For every fixed pair outside this range there are families with no
abundant point in \(I\). For each such pair, Frankl's conjecture restricted
to families with these block parameters is equivalent to Frankl's
conjecture in full generality.
\end{theorem}

For instance, a proof of abundance somewhere for exactly five disjoint
minimal triples would settle the conjecture. Four such triples already
force abundance among their twelve points. In the positive cases the
block sizes need only be bounded above by \(k\). For three blocks of size
at most six we may also drop disjointness.

\paragraph{Related work.}
Sarvate and Renaud \cite{SR1,SR2} treated singletons and pairs and
exhibited a family in which every point of the unique smallest triple
has frequency below half. See also Bruhn and Schaudt \cite[Sections 4
and 5]{BS}. Frankl-completeness asks for abundance on the union of
specified sets in \emph{every} union-closed extension. Poonen
\cite{P} introduced a weighted test for this question. Pulaj and Wood
\cite[Section 5]{PW} study restrictions on the fibers over the exterior
of the specified sets. Long \cite[Theorem 1 and Table 1]{L} gives
\(4/9\) as the infimum of the largest frequency on the union of any
positive number of prescribed disjoint triples in arbitrary extensions.
Here specifying the \emph{entire list of minimal members} requires every
nonempty row to contain a full block. This additional condition is
essential even for a single triple.

Our proof uses the fiber test with this restriction. In the construction
we must also control every exterior frequency to obtain the equivalence.
Section~\ref{sec:seven} identifies two extremal fibers for three
seven-sets. Section~\ref{sec:part} considers a separate restriction
with no exterior points and growing block sizes.

\section{A bound from completing one block}\label{sec:positive}

If a point belongs to every nonempty member, it is abundant. If two distinct
points together meet all nonempty members, their degrees sum to at
least \(|\F|\), since the top member contains both. This takes care
of at most two blocks and of three blocks of which two intersect.
A singleton or pair \(B\in\F\) also suffices. The map \(X\mapsto X\cup B\)
injects rows disjoint from \(B\) into rows containing \(B\), so the
sum of the degrees on \(B\) is at least \(|B||\F|/2\).
For disjoint blocks one can pad each smaller block to the desired size
by replacing a chosen point by several points always occurring together.
This preserves inclusion, unions and the frequencies of all original
points. It remains to prove the positive assertions at \((3,6)\) and
\((4,3)\).

Write \(I=B_1\cup\cdots\cup B_r\). Discard the empty row if present.
For each exterior part \(Y\) occurring among the remaining rows put
\[
 \HH_Y=\{X\cap I:X\in\F,\ X\ne\pp,\ X\setminus I=Y\}.
\]
Each such \emph{fiber} \(\HH\) is nonempty, is union-closed, and is
stable under adjoining any \(B_i\) by union. Each of its traces
contains a block. We shall also use the word fiber for an abstract
system with these four properties. Let \(n_s\) count its traces with
exactly \(s\) full blocks. Then \(n_0=0\) and \(n_r=1\).

A collection \(P\) of proper subsets of one block is called admissible
if a union of two of its members is either in \(P\) or the full block.
For a block of size at least three we have
\begin{equation}\label{line}
 \sum_{a\in P}(\alpha-|a|)\le C(\alpha),
 \qquad C(0)=0,\quad C(1)=1,\quad C(3/2)=2 .
\end{equation}
Only the last case requires an argument. If \(P\) has \(v\) singletons,
it has at least \(\binom v2\) pairs. The sum is at most
\(3/2+v/2-\binom v2/2\le2\). The empty collection is allowed.

\begin{lemma}\label{charge}
Let \(\alpha_1,\ldots,\alpha_{r-1}\) be any parameters for which
\eqref{line} holds with nonnegative bounds \(C(\alpha_s)\).
Set \(\alpha_0=\alpha_r=0\). Then
\begin{equation}\label{levels}
 \sum_{X\in\HH}|X|\ \ge\
 \sum_{s=1}^r\big[ks+(r-s)\alpha_s-sC(\alpha_{s-1})\big]n_s .
\end{equation}
\end{lemma}
\begin{proof}
Fix a distinguished block and the entries on all the other blocks, of
which exactly \(s\) are full, \(1\le s<r\). The proper options on the
distinguished block form an admissible collection. Whenever one occurs,
the full option occurs too. Apply \eqref{line} once for every trace with
\(s+1\) full blocks and every choice of a full block to distinguish,
including lines with no proper options. This counts every proper entry
at level \(s\) exactly once. Their sizes sum to at least
\((r-s)\alpha_s n_s-(s+1)C(\alpha_s)n_{s+1}\). Add the full entries.
\end{proof}

After subtracting \(kr/2\) per trace, the coefficients in
\eqref{levels} are as follows.
\[
\begin{array}{ccc}
\toprule
(r,k)&(\alpha_1,\ldots,\alpha_{r-1})&
\text{coefficients of }(n_1,\ldots,n_r)\\
\midrule
(3,6)&(3/2,1)&(0,0,6)\\
(4,3)&(1,1,0)&(0,0,0,6)\\
\bottomrule
\end{array}
\]
Every fiber thus contributes a surplus of at least six. Summing over
\(Y\), some point of \(I\) occurs in strictly more than half the
nonempty rows. By integrality it is abundant even after restoring the
empty row. This proves the positive assertions.

\section{Realizing low frequencies}\label{sec:realize}

In each block \(B_i\) choose a subset \(E_i\) of size \(e_i<k\).
Form a fiber by allowing either a subset of \(E_i\) or all of \(B_i\)
in block \(i\), independently, and requiring at least one full block.
Call this a \emph{product fiber} of profile \((e_1,\ldots,e_r)\).
It has the required closure properties.

First take all \(e_i=e\ge1\). With \(w=2^e+1\), the fiber size is
\(h=w^r-(w-1)^r\), and a given block is full with probability
\(p_0=w^{r-1}/h\) in a uniform trace. Otherwise its entry is uniform in
\(2^{E_i}\). Label each block cyclically and take all \(k\) simultaneous
rotations of the choices \(E_i\). Averaging the frequencies over this
list gives every point of \(I\) the same frequency
\begin{equation}\label{theta}
 \theta(r,k,e)=p_0+(1-p_0)\frac{e}{2k}.
\end{equation}
For fixed \(e\) this decreases with \(r\) and with \(k\), since
\(p_0^{-1}=w[1-(1-1/w)^r]\). The first failures in the table of
Theorem~\ref{main} are witnessed by
\[
\begin{array}{ccrrc}
\toprule
 r&k&e&h&\theta\\
\midrule
 3&7&2&61&211/427\\
 4&4&1&65&127/260\\
 5&3&1&211&308/633\\
\bottomrule
\end{array}
\]
Each value is strictly below \(1/2\).
The average so far is over a list of fibers. The next construction implements the average, while keeping
track of all new points. Compare the realization of prescribed tests
in Long \cite[Lemma 2]{L} and the use of exterior groups in \cite{A}.

\begin{lemma}\label{glue}
Let \(\cG\) be any union-closed family of size \(m\ge2\) containing
\(\pp\) and with top \(U\ne\pp\). Fix a positive multiple \(\ell\) of
\(k\), with \(\ell\ge2\). There exist families with exactly the specified
blocks \(B_1,\ldots,B_r\), and exterior points given by copies of \(U\),
whose frequencies approach, uniformly over all points,
\begin{equation}\label{limit}
 \theta(r,k,e) \quad\text{on } I,\qquad
 p_x(\cG)+\frac{1-p_x(\cG)}{\ell}
       \quad\text{on each copy of }x\in U .
\end{equation}
\end{lemma}
\begin{proof}
Repeat the list of rotations equally often to give
\(\HH_1,\ldots,\HH_\ell\). Outside \(I\) take \(\ell\) groups of \(N\)
disjoint copies of \(U\), all disjoint from one another and from \(I\).
In class \(j\) use the full set \(U\) in each copy of group \(j\),
choose independently from \(\cG\) in every other copy, and choose a
trace from \(\HH_j\) on \(I\). Each class is union-closed and has
\(hm^{(\ell-1)N}\) rows.

Include also the \(2^r\) unions of blocks with empty exterior, including
\(\pp\), and close under unions. Adding a union of blocks preserves each
class. The blocks occur, and every nonempty row contains a block.
Thus these are exactly the minimal nonempty members.

In the list of classes, counting multiplicities, the frequencies are
exactly \eqref{limit}. Any intersection of distinct classes and any
union using two classes have at least two full groups. There are at most
\[
 Q=\binom{\ell}{2}2^{rk}m^{(\ell-2)N}
\]
possible rows of this kind because \(\cG\) is union-closed. Removing
multiplicities and including all additional rows changes the total
and each degree by at most \((\ell+1)Q+2^r\). Dividing this bound by
\(\ell h m^{(\ell-1)N}\) gives a quantity tending to zero as
\(N\to\infty\), independently of the point.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
For failure on \(I\), take \(\cG=\{\pp,\{x\}\}\) and \(\ell=k\).
For sufficiently large finite \(N\), every frequency on \(I\) is below
half and every exterior frequency is above half.

Now suppose Frankl's conjecture fails. Take a counterexample as
\(\cG\), adjoining \(\pp\) if necessary, so \(p=p(\cG)<1/2\).
First choose \(\ell\) so large that \(p+(1-p)/\ell<1/2\). Then choose
\(N\) so large that all inequalities in \eqref{limit} relative to
\(1/2\) retain their strict signs. This gives a counterexample with
the specified block parameters. The converse follows by inclusion
of classes.
\end{proof}

\paragraph{Finite examples.}
For the two-row input above choose \(E_i\) to be the first \(e\)
consecutive points in each cyclic order. The following counts are
exact. Each point in \(I\) has degree \(D_I\).
\[
\begin{array}{ccrrr}
\toprule
 (r,k,e)&N&|\F|&D_I&|\F|-2D_I\\
\midrule
 (3,7,2)&8&132055922098742517&65895802755435893&264316587870731\\
 (4,4,1)&5&10193901&5036204&121493\\
 (5,3,1)&5&819699&409066&1567\\
\bottomrule
\end{array}
\]
For a nonempty set \(J\) of full exterior groups there are
\((2^N-1)^{k-|J|}\) exterior choices. In each block take the union
of the rotated subsets indexed by \(J\), of size \(u\). Every proper
subset of the block contained in this union is available, together
with the full block. Indeed one can use all classes in \(J\) with the
same exterior, put every intended full block in all of them and
distribute the remaining points among the classes that allow them.
Conversely only those choices can occur. Thus, writing
\(v=2^u+\one_{u<k}\), the fiber size is \(v^r-(v-1)^r\). The sum of
entry sizes on one fixed block is
\[
 k v^{r-1}+
 (u2^{u-1}-k\one_{u=k})\big(v^{r-1}-(v-1)^{r-1}\big).
\]
Sum with the exterior multiplicities, add \(2^r\) rows and \(k2^{r-1}\)
incidences for the empty exterior, and divide the incidence total by
\(k\) by cyclic symmetry.

\section{Extremal fibers for three seven-sets}\label{sec:seven}

Now \(r=3\) and \(k=7\). Put \(h=|\HH|\), write \(b\) for the number
of blocks absent as individual traces, and define the signed sum
\[
 \Delta=\sum_{X\in\HH}(2|X|-21).
\]
Thus \(\Delta<0\) means that the average of the 21 point frequencies
in this fiber is below half.

\begin{theorem}\label{rigid}
Every such fiber satisfies
\begin{equation}\label{three}
 61\Delta\ge-15h,\qquad
 \Delta\ge-15+7b,\qquad
 3\Delta\ge h-106+22b .
\end{equation}
The least mean frequency is \(211/427\), attained exactly by product
fibers of profile \((2,2,2)\). Deleting any \(b\) individual blocks
from such a fiber gives equality in the last two bounds. A fiber with
\(\Delta<0\) has at most 97 traces. Equality in this size bound occurs
exactly at profile \((2,2,3)\), up to a permutation of the blocks.
\end{theorem}

\subsection{The least mean}

For an admissible collection on seven points, \eqref{line} holds with
\(C(\alpha)=4(\alpha-1)\) on \(3/2\le\alpha\le2\). At the left endpoint
this was proved above. At the right endpoint \(v\) singletons force
all \(\binom v3\) triples on their points, giving the upper bound
\(2+v-\binom v3\le4\). Interpolate. At an interior parameter, equality
requires equality at both endpoints. The only possible value of \(v\)
is then two, and the bound at \(3/2\) forces precisely the four subsets
of those two points. We call the full power set of a fixed \(a\)-set
an \(a\)-cube.

In \eqref{levels} take \(\alpha_1=103/61\) and \(\alpha_2=115/61\).
All three coefficients are \(633/61\). This proves the first inequality
of \eqref{three}, since \(2\cdot633-21\cdot61=-15\).
In equality every line counted in Lemma~\ref{charge} has proper options
forming a 2-cube. In particular this holds on each block when the
other two are full. Fixing one full block and an available proper
entry on a second block also gives a 2-cube on the third. It is contained
in the first cube on that block, since we can complete the second block.
The two cubes therefore coincide. This proves the product description,
and direct counting gives \(h=61\), \(\Delta=-15\).

\begin{corollary}\label{conditional}
For families with exactly three disjoint minimal seven-sets, the
infimum of the largest frequency on \(I\), \emph{among nonempty rows},
is \(211/427\). No finite family attains this infimum.
\end{corollary}
\begin{proof}
The fiber bound gives the lower bound. Lemma~\ref{glue} gives the
upper bound since the fraction of empty rows tends to zero.
Attainment would require equality of the means in every fiber and
equal frequencies at all 21 points. Let \(Y_*\) be the exterior of
the top row. The fiber over \(Y_*\) contains every individual block
by the equality description. Any trace over any \(Y\) contains some
\(B_i\). Union with \(Y_*\cup B_i\) transfers it unchanged to the
fiber over \(Y_*\). All fibers have size 61, so all are identical.
In a product of profile \((2,2,2)\) the two chosen points per block
are more frequent than the other five, a contradiction.
\end{proof}

\subsection{Three tables}

For block \(i\) let \(P_i\) consist of its proper entries when the
other blocks are full. With distinct \(i,j\), let
\(Q=Q_{ij}\subseteq P_i\times P_j\) consist of the pairs of proper
entries when the remaining block alone is full. Containment follows
by completing one block. Write \(0\) for the empty entry, and set
\[
 Q_a=\{d:(a,d)\in Q\},\quad Q^d=\{a:(a,d)\in Q\},
 \qquad A=Q^0,\quad B=Q_0 .
\]
All lines and axes are admissible, and \(A\times B\subseteq Q\) by
union closure. Write \(b_{ij}=\one_{(0,0)\notin Q}\). Then
\(\sum_{i<j}b_{ij}=b\).

For \(t\in\{21/2,32/3\}\) put \(\beta=t-7\) and
\begin{align*}
 R_{ij}(t)={}&\sum_{(a,d)\in Q}(2\beta-2|a|-2|d|)\\
 &-\sum_{a\in P_i}(14-t+|a|)-\sum_{d\in P_j}(14-t+|d|).
\end{align*}
Each \(P_i\) is charged twice, giving the identity
\begin{equation}\label{identity}
 \Delta-(2t-21)h=42-2t-\sum_{i<j}R_{ij}(t).
\end{equation}

\begin{lemma}\label{tables}
For each pair \(i,j\),
\[
 R_{ij}(21/2)\le12-7b_{ij},\qquad
 3R_{ij}(32/3)\le56-22b_{ij}.
\]
Moreover, if \(L_{ij}=56-3R_{ij}(32/3)\le6\), then \(L_{ij}=0\)
and \(Q=P_i\times P_j\), with \(P_i,P_j\) cubes of dimensions
\((2,2)\), \((2,3)\) or \((3,2)\).
\end{lemma}

\begin{proof}
We first separate the two directions of the table. Use the constants
\[
\begin{array}{ccccc}
\toprule
 t&\lambda&c& f(a)=\lambda(\beta-2|a|)&u(a)=c-\lambda(14-t+|a|)\\
\midrule
 21/2 &1&6 &7/2-2|a| &5/2-|a|\\
 32/3 &3&20&11-6|a| &10-3|a|\\
\bottomrule
\end{array}
\]
Put \(D(P)=c-\sum_{a\in P} f(a)\). By \eqref{line} at
\(\alpha=\beta/2\), \(D(P)\ge0\), with equality exactly for a 2-cube.
If \(0\notin P\), then \(D(P)\ge\lambda\beta\) by adjoining \(0\).
For \(t=32/3\), any admissible \(P\) containing at least three
singletons has \(D(P)\ge4\), since for \(v\ge3\)
\begin{equation}\label{largeD}
 \sum_{a\in P}f(a)\le 11+5v-\binom v2-7\binom v3\le16.
\end{equation}

Write \(\lambda R_{ij}(t)=W_i+W_j\), where
\[
 W_i=\sum_{a\in P_i}u(a)
      -\sum_{a\in P_i\setminus\{0\}}D(Q_a)-\one_{0\in P_j}D(A)
\]
and \(W_j\) is the transpose. Indeed, the nonzero lines are charged
to their own index and the two zero lines to the opposite index.
Expanding \(D(A)\), and using \(0\notin Q_a\) when \(a\notin A\),
we obtain, with \(\sigma(A)=\sum_{a\in A}(u(a)+f(a))\),
\begin{align}
 W_i\le{}&
 -c\one_{0\in P_j}+\sigma(A)+u(0)\one_{0\in P_i\setminus A}
 \nonumber\\
 &-\sum_{a\in A\setminus\{0\}}D(Q_a)
 -\sum_{a\in P_i\setminus(A\cup\{0\})}(\lambda\beta-u(a)).
 \label{axis}
\end{align}
When \(0\notin P_j\) the axis \(A\) is empty. Each summand in the last
sum is positive.

For \(t=21/2\) we have \(\sigma(A)=3\sum_{a\in A}(2-|a|)\le12\),
or at most six if \(0\notin A\). With the origin present,
\(W_i,W_j\le6\). Without it, each is at most \(5/2\), including
when one of the zero indices is missing. This gives the first bound.

\smallskip
\noindent\emph{The axis estimate for \(t=32/3\).}
Now \(\sigma(A)=3s(A)\), where
\begin{equation}\label{axisbound}
 s(A)=\sum_{a\in A}(7-3|a|)\le
 \begin{cases}
 12&v\le1,\\
 16&v=2,\\
 20&v\ge3
 \end{cases}
\end{equation}
and \(v\) counts singletons in \(A\). We may add \(0\) when proving
this bound.

If \(v\ge2\), the subsets of size at most four forced by those
singletons give
\[
 s(A)\le 7+4v+\binom v2-2\binom v3-5\binom v4 .
\]
Indeed each pair involving a point outside the \(v\) singletons forces
a triple by union with a singleton outside the pair. Each such triple
can be used at most twice, since the point removed must be one of the
\(v\) singletons and the triple has an outside point. These triples
therefore pay for all additional pairs. Larger sets have negative
weight. The displayed expression is 16 for \(v=2\), 20 for \(v=3\)
and at most 16 for \(4\le v\le7\).

If \(v=1\), let \(p\) pairs contain its point and let \(q\) avoid it.
The number of triples is at least \(\max(q,\binom p2)\), by adjoining
the point or taking unions of two incident pairs. Thus
\(
 s(A)\le11+p+q-2\max(q,\binom p2)
 \le11+p-\binom p2\le12.
\)
If \(v=0\), view the \(p\) pairs as a graph on seven vertices.
With degrees \(d_i\), the number of triples is at least
\(\frac13\sum_i\binom{d_i}2\ge(2p^2/7-p)/3\).
Hence \(s(A)\le7+5p/3-4p^2/21<12\), proving \eqref{axisbound}.

\smallskip
\noindent\emph{Missing origins.}
If \(0\notin P_j\), \eqref{axis} gives \(W_i\le10\one_{0\in P_i}\).
If \(0\in P_i\), then \(s(B)\le20-7\), so \(W_j\le-20+3(20-7)=19\).
If both indices are missing we have \(W_i,W_j\le0\). Thus the sum
is at most \(29<34\) whenever either index is missing.
If both indices occur but \(Q\) lacks the origin, adjoining the origin
increases \(3R_{ij}\) by 22. This preserves admissibility of all
lines and the inclusion of the product of the axes. It therefore
suffices to prove the remaining claims for a table with the origin.

\smallskip
\noindent\emph{Tables with the origin.}
Abbreviate \(L=L_{ij}\). Adding the two estimates \eqref{axis} gives
\begin{equation}\label{loss}
 L\ge 3(32-s(A)-s(B))+D_*+U_* ,
\end{equation}
where \(D_*\) sums \(D(Q_a)\) over nonzero \(a\in A\) and \(D(Q^d)\)
over nonzero \(d\in B\). Each extra index \(a\in P_i\setminus A\)
contributes \(1+3|a|\ge4\) to \(U_*\), and likewise on the other side.

Call an axis large if it has at least three singletons.
Two observations about \(D\) will be useful. An admissible line
strictly containing a 2-cube has \(D\ge4\). A third singleton gives
this by \eqref{largeD}, and otherwise every extra entry costs at
least seven if it has size at least three. An extra pair costs one
and forces an extra triple by union with a singleton. Likewise a line
strictly containing a 3-cube has \(D\ge11\). The cube itself has
\(D=4\), and a fourth singleton is covered by \eqref{largeD} at
\(v\ge4\). Without a fourth singleton the same argument gives at
least seven more.

If both axes are large, each has at least seven nonzero entries.
Since \(A\times B\subseteq Q\), we have \(D_*\ge2\cdot7\cdot4=56\),
whereas the first term in \eqref{loss} is at least \(-24\).

If neither axis is large, \eqref{axisbound} gives \(L\ge0\).
For \(L\le6\), each axis must have score at least 14 and hence exactly
two singletons. Any extra entry beyond the 2-cube on either axis forces
a loss of at least four on each of at least three lines indexed by
nonzero entries of the opposite axis. Thus both axes are 2-cubes.

Suppose only \(A\) is large and let \(n=|B|-1\). Each of the \(n\)
nonzero columns indexed by \(B\) contains \(A\), so
\[
 L\ge 3(20-s(A))+3(16-s(B))+4n-12+U_* .
\]
For \(n=0,1,2\), the respective upper bounds on \(s(B)\) are
\(7,11,12\), giving \(L>6\). The same conclusion holds for \(n\ge5\).
For \(n=4\), \(s(B)\le15\). Indeed, with two singletons there is room
for just one entry beyond their cube and this cannot be a pair, as it
would force a further triple. With fewer singletons use \eqref{axisbound}.
This gives \(L\ge7\). Finally \(n=3\) gives \(L\ge0\), and \(L\le6\)
requires \(B\) to be a 2-cube. If \(A\) had any entry beyond a 3-cube, each of the three indicated columns would
have \(D\ge11\), again impossible. Thus \(A\) is a 3-cube.

In all cases left with \(L\le6\) the axes are cubes and the first
two terms in \eqref{loss} sum to at least zero. There can be at most
one extra index. Its line cannot be empty, since then
\(D(\pp)=20\) would improve the estimate \(D\ge11\) used in
\eqref{axis} by nine. An entry on that line has opposite index nonzero
and on the opposite axis. The corresponding transverse line now
strictly contains its required cube. Its loss increases by at least
four over the cube value, in addition to the extra index cost of at
least four. This contradicts \(L\le6\). Hence \(Q=P_i\times P_j\).
Substitution gives \(L=0\) in each of the stated cases.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{rigid}]
Apply Lemma~\ref{tables} in \eqref{identity} at the two values of \(t\).
This gives the last two inequalities of \eqref{three}. Removing
\(b\) individual blocks from the \((2,2,2)\) product preserves the
fiber properties and gives \((h,\Delta)=(61-b,-15+7b)\).
For the size bound, \eqref{identity} gives
\[
 h+\sum_{i<j} L_{ij}=106+3\Delta .
\]
If \(h\ge97\) and \(\Delta<0\), the sum of the three nonnegative
losses is at most six. All three tables are therefore products with
zero loss. The common lists \(P_i\) are cubes, at most one of
dimension three and the others of dimension two. This determines
the whole fiber, since the top, the lists and the three tables
exhaust its traces. Profile \((2,2,2)\) has size 61, and
\((2,2,3)\) has size \(5^2\cdot9-4^2\cdot8=97\) and
\(\Delta=-3\), as claimed.
\end{proof}

For example, if no point of \(I\) is abundant in the original family,
let \(M\) count its nonempty members, \(N\) its nonempty fibers and
\(B=\sum_Y b_Y\). For each point of \(I\), twice its degree is at
most \(M\), even if \(\pp\) belonged to the family. Summing
\eqref{three} with \(\sum_Y\Delta_Y\le0\) gives
\[
 7B\le15N,\qquad M+22B\le106N.
\]
There is no bound here on the number of exterior parts.

\section{When the blocks partition the ground set}\label{sec:part}

The construction in Lemma~\ref{glue} uses exterior points. We next
remove them by allowing the common block size to grow. Put
\[
 c_*=\inf_{\F}p(\F)
\]
over all families in Section~1. We may require \(\pp\in\F\), since
adding it can only decrease the maximum frequency. In particular
\(0\le c_*\le1/2\), and the conjecture is equivalent to \(c_*=1/2\).

For \(r\ge3\) and \(0<\eps<1\), let \(c_r(\eps)\) be the infimum
of \(p(\F)\) subject to the following conditions.
\begin{itemize}
\setlength\itemsep{2pt}
\item The \(r\) blocks have the same size and partition the ground set.
There is an action of the symmetric group \(S_r\) on the points
preserving \(\F\) and inducing its natural action on the blocks.
\item More than a fraction \(1-\eps\) of all rows have exactly one
full block.
\item For each nonempty set \(S\) of indices of full blocks, the
possible entries on the remaining blocks form a Cartesian product.
For \(|S|\ge2\) the list of proper options on each remaining block
is independent of \(S\).
\end{itemize}

\begin{theorem}\label{partition}
For every such \(\eps\),
\[
 c_3(\eps)=\frac{1+c_*}{3},\qquad
 c_r(\eps)\le\frac{1+(r-2)c_*}{r}\quad(r\ge4).
\]
Consequently for any fixed \(r\ge3\) and \(\eps>0\) as above, the
conjecture on the specified class is equivalent to the full conjecture.
\end{theorem}

\subsection{The construction}

Start with \(\cG\), \(m\), \(U\) as in Lemma~\ref{glue}, with
\(p=p(\cG)\). We can make \(m\) arbitrarily large at fixed \(p\) by
taking Cartesian powers on disjoint ground sets. Put \(d=r-1\).
A single cell consists of \(d\) disjoint copies of \(U\) and one new
point \(z\). Choose a member of \(\cG\) in each copy. Allow \(z\) as
an optional additional point when at least one choice is \(U\), and
forbid it otherwise. This gives a union-closed family \(\D\). Let
\(\cA_i\) be its section requiring copy \(i\) to be empty. It is
union-closed, contains the empty set and omits the top. With
\[
 T_s=2m^s-(m-1)^s,\qquad t=|\D|=T_d,\qquad a=|\cA_i|=T_{d-1}
\]
we have the strict inequality
\begin{equation}\label{strict}
 a^d>t^{d-1}.
\end{equation}
Indeed, for \(u=1-1/m\),
\[
 (2-u^s)^2-(2-u^{s-1})(2-u^{s+1})=2u^{s-1}(1-u)^2>0.
\]
Thus \(T_s/T_{s-1}\) strictly decreases. Since \(T_0=1\), the
geometric means \(T_s^{1/s}\) strictly decrease as well.
Without the point \(z\) equality would hold in \eqref{strict}.

In a section there are \(s=d-1\) free copies. A point of degree \(g\)
in \(\cG\), in one of the free copies, and the extra point \(z\)
have respective frequencies
\begin{equation}\label{sectionfreq}
 \frac{2gm^{s-1}-(g-1)(m-1)^{s-1}}{T_s},
 \qquad \frac{m^s-(m-1)^s}{T_s}.
\end{equation}
These differ from \(g/m\) and zero respectively by \(O_d(1/m)\)
uniformly over points. Indeed only the fraction at most \(s/m\)
of tuples having a full copy acquires a second option.

Use \(N\) disjoint cells in each block \(j\), with the copies in each
cell indexed by \([r]\setminus\{j\}\), where \([r]=\{1,\ldots,r\}\).
The full block is the top of \(\D^N\). Include \(\pp\). For each
nonempty set \(S\) of indices declare those blocks full and in each
other block \(j\) use the following independent choices.
\[
\begin{array}{c|l}
 S=\{i\}&\text{any member of }\cA_i^N\\
 |S|\ge2&\text{any member of }\D^N\text{ except its top}
\end{array}
\]
Two rows with the same unique full block stay in their class under
union. All other unions of nonempty rows have at least two full blocks,
and the remaining entries lie in \(\D^N\). This proves closure.
Each block occurs alone and every nonempty row contains a block.
Permuting both the block labels and the copy labels in each cell
gives the required action.

Exactly \(r a^{dN}\) rows have a unique full block. The number of
other rows is at most
\[
 1+\sum_{s=2}^r\binom rs t^{(r-s)N}
 \le 1+2^r t^{(d-1)N}.
\]
Their proportion tends to zero by \eqref{strict}. Among rows with
a unique full block, an ordinary point is always present for one
choice of that block, always absent for the choice indexed by its
copy, and has the first frequency in \eqref{sectionfreq} for each
of the other \(r-2\) choices. A point \(z\) is always present for
one choice and has the second frequency for all other choices.
Hence the maximum frequency can be made arbitrarily close to
\((1+(r-2)p)/r\), first choosing \(m\) large and then \(N\) large.
This proves all the upper bounds by taking the infimum over \(\cG\).
If \(p<1/2\), the limit is strictly below half, so finite parameters
suffice for the equivalence.

\subsection{The lower bound for three blocks}

Assume only that the three blocks partition the ground set and that,
for each \(i\), exactly \(q\) rows have \(B_i\) as their unique full
block. This equality follows from the symmetry above. Add \(\pp\)
if missing, which suffices for a lower bound. Let \(t_i\) count rows
in which only \(B_i\) is proper. We have \(t_i\ge1\) by taking the
union of the other two blocks. Choose \(i\) maximizing \(t_i\), and
denote the other indices by \(j,k\). Define
\[
 \F_i=\{X\setminus B_i:B_i\subseteq X\in\F\},
 \qquad m_i=|\F_i|=q+1+t_j+t_k .
\]
This smaller union-closed family has a nonempty top. Write
\(\gamma=p(\F_i)\), \(P=p(\F)\), \(M=|\F|=2+3q+t_i+t_j+t_k\).
A point attaining \(\gamma\) lies in one of the two remaining blocks,
say \(B_j\). Outside the rows used to define \(\F_i\), it occurs in
at least the \(q\) rows with only \(B_j\) full and the \(t_i\) rows
with \(B_j,B_k\) full. Thus
\begin{align*}
 PM &\ge\gamma m_i+q+t_i,\\
 (3P-1-\gamma)M
 &\ge(2-\gamma)(t_i-1)+(2\gamma-1)(t_j+t_k).
\end{align*}
For \(\gamma\ge1/2\) the last expression is nonnegative. Otherwise
it is at least \((3t_i+1)\gamma-2\). Completing either proper block
in a row whose sole full block is \(B_i\) shows that its two proper
entries come from lists of sizes \(t_j,t_k\). Thus \(q\le t_jt_k\).
Counting the rows of \(\F_i\) containing an entire remaining block gives
\[
 \gamma\ge\frac{1+\max(t_j,t_k)}{q+1+t_j+t_k}
 \ge\frac1{1+\min(t_j,t_k)}\ge\frac1{1+t_i}.
\]
It follows that \((3t_i+1)\gamma-2\ge(t_i-1)/(1+t_i)\ge0\).
Hence \(3P\ge1+\gamma\ge1+c_*\). This proves Theorem~\ref{partition}.
In particular a counterexample under the equal-count condition would
give a smaller counterexample with \(1/2-\gamma\ge3(1/2-P)\).
The argument gives no partition hypothesis for the smaller family.

\subsection{A cardinality formulation}

\begin{corollary}\label{cardinal}
For every fixed \(d\ge2\), Frankl's conjecture is equivalent to the
following assertion. Let \(\D\) be union-closed with \(\pp\in\D\)
and nonempty top. Let \(\cA_1,\ldots,\cA_d\subseteq\D\) be union-closed,
each containing \(\pp\) and omitting the top of \(\D\). Then
\[
 \left(\ \sum_{i=1}^d p_x(\cA_i)<\frac{d-1}{2}
    \quad\text{for every }x\in\bigcup\D\ \right)
 \quad\Longrightarrow\quad
 \prod_{i=1}^d|\cA_i|\le|\D|^{d-1}.
\]
\end{corollary}
\begin{proof}
If Frankl's conjecture fails, use the cell construction with a
counterexample as \(\cG\) and \(m\) sufficiently large. Each ordinary
point occurs in only \(d-1\) sections and the extra point has frequency
\(O_d(1/m)\) in each section. Thus \eqref{sectionfreq} gives the
strict premise and \eqref{strict} contradicts the conclusion.

Conversely, given a violation of the implication, use \(r=d+1\)
blocks as in the construction. In block \(j\) use \(N\) copies of
one cell for every bijection from \([r]\setminus\{j\}\) to \([d]\).
Each cell uses \(\D\), with section \(\cA_{\pi(i)}\) in the cell
indexed by \(\pi\) when the only full block is \(i\ne j\).
For at least two full blocks allow all proper choices from the
whole product on each remaining block. The same union argument applies.
Each class with a specified unique full block has
\((\prod_i|\cA_i|)^{d!N}\) rows, since in each of the \(d\)
remaining blocks each label occurs \((d-1)!\) times per repetition.
Any class with at least two full blocks has at most
\(|\D|^{(d-1)d!N}\) rows, exponentially fewer. Among the rows
with a unique full block each copy of \(x\) has frequency
\((1+\sum_i p_x(\cA_i))/(d+1)<1/2\). There are only finitely many
such frequency values, so for large finite \(N\) all points remain
below half in the whole family.
\end{proof}

\paragraph{Scope and verification.}
The general conjecture remains open. The bound of 97 concerns a
single fiber with negative signed sum. The infimum in
Corollary~\ref{conditional} excludes the empty row, whereas
Theorems~\ref{main} and \ref{partition} count it whenever present.
All proofs are analytic. The optional programs in \texttt{anc/}
check the arithmetic, finite constructions and selected families of
tables independently of the proofs.
\paragraph{Acknowledgment and licenses.}
OpenAI Codex assisted with the mathematical arguments, verification programs and writing.
The text was generated primarily with AI. The author takes responsibility
for the paper. The text is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The accompanying code is also available under the MIT license.

\raggedright

\end{document}